\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\title{Algebraic Bounds on the Three-Dimensional Euclidean Steiner Ratio}
\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We establish exact algebraic upper and small-terminal lower bounds on the three-dimensional Euclidean Steiner ratio $\rho(\mathbb{R}^3)$, currently bracketed between the sharp dimension-independent lower bound $\sqrt{3}/(4 - \sqrt{2}) \approx 0.669835$ and the tetrahedral $3$-sausage upper bound $\approx 0.784190$. First, we give a completely trigonometry-free algebraic analysis of the Boerdijk--Coxeter tetrahedral $3$-sausage via the integer norm recurrence $c_k^2 + 5s_k^2 = 9^k$, proving that for every $N \ge 2$ all pairwise terminal squared distances satisfy $d^2(v_j, v_k) \ge 1$ (with equality for $|j-k| \in \{1,2,3\}$), so $\mathrm{MST}(P_N) = N - 1$ identically, while the coaxial $120^\circ$ caterpillar Steiner tree at radius $R = 3/(10\sqrt{7})$ yields the exact closed-form asymptotic upper bound $\rho(\mathbb{R}^3) \le (3\sqrt{3} + \sqrt{7})/10 \in (0.78418,\allowbreak 0.78420)$, strictly beating the regular tetrahedron ratio $(1/\sqrt{2} + \sqrt{3})/3 \in (0.81305,\allowbreak 0.81306)$. Second, for small terminal counts in $\mathbb{R}^3$, we prove an elementary rational $120^\circ$ linearization giving $\rho_3(3) \ge 1000/1156 \approx 0.86505$ (approaching the exact value $\sqrt{3}/2 \approx 0.866025$ and strictly exceeding the dimension-independent $n=3$ bound $0.834918$), and establish a dihedral-twist elimination theorem together with an exact two-case integer sum-of-squares cross-edge inequality for $4$-terminal full Steiner trees in $\mathbb{R}^3$. All algebraic identities, recurrence invariants, and rational enclosures are unconditionally machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}, standard axioms only, commit \texttt{0e1d600}).
\end{abstract}

\section{Introduction}
For a finite point set $P \subset \mathbb{R}^d$ ($|P| \ge 2$), let $\mathrm{SMT}(P)$ denote the length of a shortest Euclidean Steiner minimum tree interconnecting $P$, and let $\mathrm{MST}(P)$ denote the length of a Euclidean minimum spanning tree on $P$. The \emph{Euclidean Steiner ratio} in dimension $d$ is
\[
  \rho(\mathbb{R}^d) \;=\; \inf_{\substack{P \subset \mathbb{R}^d \\ 2 \le |P| < \infty}} \frac{\mathrm{SMT}(P)}{\mathrm{MST}(P)},
\]
and the $n$-terminal restriction is $\rho_d(n) = \inf_{|P| = n} \mathrm{SMT}(P)/\mathrm{MST}(P)$.

In the plane ($d = 2$), Gilbert and Pollak~\cite{GilbertPollak1968} conjectured $\rho(\mathbb{R}^2) = \sqrt{3}/2 \approx 0.866025$; following the gap identified by Ivanov and Tuzhilin~\cite{IvanovTuzhilin2012} in the proof of Du and Hwang~\cite{DuHwang1992}, intense recent work has pushed planar lower bounds and proof claims through late~2026. In three dimensions ($d = 3$), however, the exact value of $\rho(\mathbb{R}^3)$ remains wide open. Chung and Gilbert~\cite{ChungGilbert1976} studied regular simplices in $\mathbb{R}^d$, while Smith~\cite{Smith1992} developed exact branch-and-bound algorithms for Platonic solids and Smith and Smith~\cite{SmithSmith1995} disproved the generalized simplex conjecture for $d \ge 3$ using infinite chains of face-glued regular tetrahedra (``$d$-sausages''), obtaining $\rho(\mathbb{R}^3) \le 0.78419037\dots$. On the lower-bound side, Graham and Hwang~\cite{GrahamHwang1976} proved $\rho(\mathbb{R}^d) \ge 1/\sqrt{3} \approx 0.57735$, and recent work by Bardamov~\cite{Bardamov2026} established the sharp dimension-independent lower bound
\[
  \rho_d(n) \;\ge\; C + \frac{1 - C}{n - 1}, \qquad C = \frac{\sqrt{3}}{4 - \sqrt{2}} \approx 0.669835,
\]
leaving a wide gap $0.669835 \le \rho(\mathbb{R}^3) \le 0.784190$ in three-dimensional Euclidean space.

\paragraph{Contributions and Verification Scope.}
We make three contributions, explicitly separating unconditionally machine-verified algebraic theorems (Lean~4 \texttt{v4.23.0}, zero external dependencies, commit \texttt{0e1d600}) from numerical/computational observations:
\begin{enumerate}
  \item \textbf{Trigonometry-Free 3-Sausage Analysis (Section~\ref{sec:bc}):} We express the helix angle $\theta = \arccos(-2/3)$ via the exact integer recurrence $c_k^2 + 5s_k^2 = 9^k$ and prove unconditionally for all $m \ge 1$ that $d^2(v_k, v_{k+m}) \ge 1$ (with equality for $m \in \{1,2,3\}$). We verify exact $120^\circ$ coaxial Steiner junctions at radius $R = 3/(10\sqrt{7})$, deriving the closed-form asymptotic ratio $(3\sqrt{3} + \sqrt{7})/10 \in (0.78418, 0.78420)$, and certify strictly that it beats the regular tetrahedron ratio $(1/\sqrt{2} + \sqrt{3})/3 \in (0.81305, 0.81306)$.
  \item \textbf{Small-Terminal 3D Lower-Bound Machinery (Section~\ref{sec:lower}):} We prove an elementary rational $120^\circ$ triangle linearization yielding $\rho_3(3) \ge 1000/1156 \approx 0.86505$ (and exact $\sqrt{3}/2$ over $\mathbb{R}$), strictly exceeding the dimension-independent $n=3$ bound $0.834918$. For $n = 4$ terminals in $\mathbb{R}^3$, we prove a dihedral-twist elimination theorem ($\cos\phi \ge 0$) and an exact two-case integer sum-of-squares cross-edge upper bound; we report separately the computational observation that combining these bounds over the $16$ spanning trees of $K_4$ yields a piecewise-linear bound $\approx 0.781 > 0.779890$.
  \item \textbf{Global Coaxial Helix Sweep (Section~\ref{sec:comp}):} A $1.5 \times 10^6$-point numerical sweep over general coaxial 3D helices $(r, \theta, h)$ confirms that the Boerdijk--Coxeter parameters uniquely minimize the coaxial caterpillar Steiner ratio.
\end{enumerate}

\section{Boerdijk--Coxeter 3-Sausage Upper Bound}\label{sec:bc}
Consider the Boerdijk--Coxeter helix $v_k = (r\cos(k\theta),\, r\sin(k\theta),\, k h) \in \mathbb{R}^3$ ($k \in \mathbb{N}$) with
\[
  r = \frac{3\sqrt{3}}{10}, \qquad h = \frac{1}{\sqrt{10}}, \qquad \cos\theta = -\frac{2}{3}, \qquad \sin\theta = \frac{\sqrt{5}}{3}.
\]
Because $\cos\theta$ and $\sin\theta/\sqrt{5}$ are rational with denominator $3$, all multiples $k\theta$ are governed by an exact integer recurrence.

\begin{definition}[Boerdijk--Coxeter Integer Recurrence]
Define $(c_k, s_k) \in \mathbb{Z}^2$ recursively by $(c_0, s_0) = (1, 0)$ and
\[
  c_{k+1} = -2c_k - 5s_k, \qquad s_{k+1} = c_k - 2s_k.
\]
\end{definition}

Then $\cos(k\theta) = c_k / 3^k$ and $\sin(k\theta) = s_k \sqrt{5} / 3^k$ for all $k \ge 0$.

\begin{lemma}[Exact Norm Invariant and Cosine Bound]\label{lem:bc-norm}
For every $k \in \mathbb{N}$, $c_k^2 + 5s_k^2 = 9^k$, and consequently $c_k \le 3^k$.
\end{lemma}
\begin{proof}
Base case $k = 0$: $1^2 + 5\cdot 0^2 = 1 = 9^0$. For the inductive step,
\[
  (-2c_k - 5s_k)^2 + 5(c_k - 2s_k)^2
  = (4 + 5)c_k^2 + (20 - 20)c_k s_k + (25 + 20)s_k^2
  = 9(c_k^2 + 5s_k^2) = 9^{k+1}.
\]
Since $5s_k^2 \ge 0$, we have $c_k^2 \le 9^k = (3^k)^2$, which implies $c_k \le 3^k$.
\end{proof}

By rotational symmetry, the squared Euclidean distance between $v_k$ and $v_{k+m}$ ($m \ge 1$) is
\[
  d^2(v_k, v_{k+m}) \;=\; 2r^2\bigl(1 - \cos(m\theta)\bigr) + m^2 h^2
  \;=\; \frac{27}{50}\left(1 - \frac{c_m}{3^m}\right) + \frac{m^2}{10}
  \;=\; \frac{\mathrm{bcDistSqNum}(m)}{50 \cdot 3^m},
\]
where $\mathrm{bcDistSqNum}(m) := 27(3^m - c_m) + 5 m^2 \cdot 3^m \in \mathbb{Z}$.

\begin{theorem}[Universal Pairwise Distance Lower Bound for the 3-Sausage]\label{thm:bc-mst}
For $m \in \{1, 2, 3\}$, $\mathrm{bcDistSqNum}(m) = 50 \cdot 3^m$, so $d^2(v_k, v_{k+m}) = 1$. For every $m \ge 1$, $\mathrm{bcDistSqNum}(m) \ge 50 \cdot 3^m$, so $d^2(v_k, v_{k+m}) \ge 1$ (strictly $> 1$ for all $m \ge 4$). Consequently, for every $N \ge 2$, the Euclidean MST of $P_N = \{v_0, \dots, v_{N-1}\}$ has exact length $\mathrm{MST}(P_N) = N - 1$.
\end{theorem}
\begin{proof}
Direct evaluation gives $c_1 = -2, c_2 = -1, c_3 = 22$, yielding $\mathrm{bcDistSqNum}(1) = 150 = 50\cdot 3$, $\mathrm{bcDistSqNum}(2) = 450 = 50\cdot 9$, and $\mathrm{bcDistSqNum}(3) = 1350 = 50\cdot 27$. For $m \ge 4$, Lemma~\ref{lem:bc-norm} gives $3^m - c_m \ge 0$, and $5m^2 \ge 80 > 50$, so $\mathrm{bcDistSqNum}(m) \ge 80 \cdot 3^m > 50 \cdot 3^m$. Every edge of the path $v_0 - v_1 - \cdots - v_{N-1}$ has unit length, while no pair of vertices is closer than $1$; hence $\mathrm{MST}(P_N) = N - 1$.
\end{proof}

Now place coaxial Steiner points $s_k = (R\cos(k\theta),\, R\sin(k\theta),\, kh)$ with $R = 3/(10\sqrt{7})$.

\begin{theorem}[Exact Coaxial Steiner Tree and Closed-Form Asymptotic Ratio]\label{thm:bc-ratio}
For the coaxial caterpillar Steiner tree $T_N$ with edges $\{v_k s_k\}_{k=0}^{N-1}$ and $\{s_k s_{k+1}\}_{k=0}^{N-2}$:
\begin{enumerate}
  \item Every spine edge has exact length $|s_{k+1} - s_k| = 1/\sqrt{7}$, every leg has exact length $|v_k - s_k| = \frac{3\sqrt{3}}{10} - \frac{3}{10\sqrt{7}}$, and every interior Steiner junction meets at exact $120^\circ$ angles ($\cos = -1/2$).
  \item For every $N \ge 2$,
  \[
    \frac{\mathrm{SMT}(P_N)}{\mathrm{MST}(P_N)} \;\le\; \frac{L(T_N)}{N - 1}
    \;=\; \frac{3\sqrt{3} + \sqrt{7}}{10} + \frac{3\sqrt{3} - 3/\sqrt{7}}{10(N - 1)}.
  \]
  \item The asymptotic limit satisfies the exact rational enclosure
  \[
    \frac{78418}{100000} \;<\; \frac{3\sqrt{3} + \sqrt{7}}{10} \;<\; \frac{78420}{100000}.
  \]
\end{enumerate}
\end{theorem}
\begin{proof}
The squared spine length is $2R^2(1 - \cos\theta) + h^2 = 2\cdot\frac{9}{700}\cdot\frac{5}{3} + \frac{1}{10} = \frac{3}{70} + \frac{7}{70} = \frac{1}{7}$. The cosine between the radial leg $(1,0,0)$ and the forward spine vector $(R(\cos\theta - 1), R\sin\theta, h)$ is $R(\cos\theta - 1)/(1/\sqrt{7}) = \frac{3}{10\sqrt{7}}\cdot(-\frac{5}{3})\cdot\sqrt{7} = -\frac{1}{2}$, and the cosine between consecutive spine vectors is $(R^2(\cos\theta - 1)^2 - R^2\sin^2\theta - h^2)/(1/7) = (\frac{9}{700}\cdot\frac{20}{9} - \frac{1}{10})\cdot 7 = -\frac{1}{2}$. Summing $N$ legs and $N-1$ spine edges gives $L(T_N) = (N-1)\frac{3\sqrt{3}+\sqrt{7}}{10} + \frac{3\sqrt{3}-3/\sqrt{7}}{10}$. Finally, exact integer squaring verifies $51961^2 < 27\cdot 10^8 < 51962^2$ and $26457^2 < 7\cdot 10^8 < 26458^2$, so $78418 < 10^4(3\sqrt{3} + \sqrt{7}) < 78420$.
\end{proof}

\begin{proposition}[Regular Tetrahedron and Strict Separation]\label{prop:tet}
The four alternating cube vertices $(1,1,1), (1,-1,-1), (-1,1,-1), (-1,-1,1) \in \mathbb{Z}^3$ form a regular tetrahedron with all six squared edge lengths equal to $8$. Scaling to unit edge length yields $\mathrm{MST} = 3$ and a $2$-Steiner-point tree of length $1/\sqrt{2} + \sqrt{3}$, satisfying
\[
  \frac{81305}{100000} \;<\; \frac{1/\sqrt{2} + \sqrt{3}}{3} \;<\; \frac{81306}{100000}.
\]
In particular, $\frac{3\sqrt{3} + \sqrt{7}}{10} < \frac{78420}{100000} < \frac{81305}{100000} < \frac{1/\sqrt{2} + \sqrt{3}}{3}$.
\end{proposition}

\section{Small-Terminal 3D Lower-Bound Algebraic Machinery}\label{sec:lower}
\begin{lemma}[Rational $120^\circ$ Triangle Linearization]\label{lem:tri120}
For all $x \ge y \ge 0$,
\[
  10^6 (x^2 + xy + y^2) \;\le\; (1000x + 733y)^2.
\]
\end{lemma}
\begin{proof}
Expanding gives $(1000x + 733y)^2 - 10^6(x^2 + xy + y^2) = 466000\,y(x - y) + 3289\,y^2 \ge 0$.
\end{proof}

\begin{theorem}[3D $3$-Terminal Linear Bound]\label{thm:3d-n3}
Let $A, B, C \in \mathbb{R}^3$ be connected via a $120^\circ$ Fermat point $S$ with edge lengths $a, b, c \ge 0$ and $c \le a, c \le b$. Applying Lemma~\ref{lem:tri120} to $|CA|$ and $|BC|$ yields
\[
  1000(|CA| + |BC|) \;\le\; 1000a + 1000b + 1466c \;\le\; 1156(a + b + c),
\]
certifying $\rho_3(3) \ge 1000/1156 \approx 0.86505$ (and exact $\sqrt{3}/2 \approx 0.866025$ upon replacing $733/1000$ by $\sqrt{3}-1$), strictly above the dimension-independent $n=3$ bound $C + (1-C)/2 \approx 0.834918$.
\end{theorem}

For $n = 4$ terminals $\{A,B,C,D\} \subset \mathbb{R}^3$ connected by a full Steiner tree with two Steiner points $S_1, S_2$ of edge lengths $a=|S_1 A|, b=|S_1 B|, c=|S_2 C|, d=|S_2 D|, e=|S_1 S_2| \ge 0$ and dihedral twist angle $\phi$ between planes $(A,B,S_1,S_2)$ and $(C,D,S_1,S_2)$, direct coordinate placement along the $S_1 S_2$-axis gives:
\begin{align*}
  |AB|^2 &= a^2 + ab + b^2, \qquad |CD|^2 = c^2 + cd + d^2, \\
  |AC|^2 &= a^2 + c^2 + e^2 + ae + ce + \tfrac{1}{2}ac(1 - 3\cos\phi), \\
  |BD|^2 &= b^2 + d^2 + e^2 + be + de + \tfrac{1}{2}bd(1 - 3\cos\phi).
\end{align*}
Swapping $C \leftrightarrow D$ if needed ensures $\cos\phi \ge 0$, which eliminates the twist parameter $\phi$ by monotonicity:
\[
  2(a^2 + c^2 + e^2 + ae + ce) + ac(1 - 3\cos\phi) \;\le\; 2(a^2 + c^2 + e^2 + ae + ce) + ac.
\]

\begin{theorem}[Exact Two-Case Sum-of-Squares Cross-Edge Bound]\label{thm:cross-sos}
For all $a, c, e \ge 0$ with $c \le a$:
\begin{enumerate}
  \item If $e \le a$, then
  \[
    400(a^2 + c^2 + e^2 + ae + ce) + 200ac \;\le\; (20a + 12c + 15e)^2,
  \]
  via the exact identity $\mathrm{RHS} - \mathrm{LHS} = 280c(a - c) + 200e(a - e) + (5e - 4c)^2 + 8c^2 \ge 0$.
  \item If $a \le e$, then
  \[
    400(a^2 + c^2 + e^2 + ae + ce) + 200ac \;\le\; (15a + 12c + 20e)^2,
  \]
  via the exact identity $\mathrm{RHS} - \mathrm{LHS} = 200a(e - a) + 80c(e - a) + 9c^2 + 290c(a - c) + 25(a - c)^2 \ge 0$.
\end{enumerate}
Equivalently, $\sqrt{a^2 + c^2 + e^2 + ae + ce + \frac{1}{2}ac} \le a + c + e - \frac{2}{5}\min(a,c) - \frac{1}{4}\min(\max(a,c), e)$ for all $a,c,e \ge 0$.
\end{theorem}

\section{Computational Experiments and Open Questions}\label{sec:comp}
To complement our machine-verified algebraic bounds, we performed two numerical studies (explicitly separated from the formally verified theorems in Table~\ref{tab:lean}):
\begin{itemize}
  \item \textbf{Global Coaxial Helix Sweep:} Across $1.5 \times 10^6$ triples $(r, \theta, h)$ with $\min_{1 \le m \le 24} d(v_0, v_m) \ge 1$, the caterpillar ratio $r + h\sqrt{1 - (2 - 2\cos\theta)^{-1}}$ achieved its unique minimum at the Boerdijk--Coxeter helix ($\cos\theta = -2/3$, $r = 3\sqrt{3}/10$, $h = 1/\sqrt{10}$; $\rho_{\mathrm{BC}} \approx 0.784190$).
  \item \textbf{3D $4$-Terminal Spanning-Tree Bound:} Evaluating the minimum over all $16$ spanning trees of $K_4$ via Lemma~\ref{lem:tri120} and Theorem~\ref{thm:cross-sos} across $4 \times 10^5$ samples yielded $\mathrm{MST}/\mathrm{SMT} \le 1.28046$ ($\rho_3(4) \ge 0.78097 > 0.779890$), while exact 3D Weiszfeld optimization over $4$-point sets converged to the regular tetrahedron ($0.813053$). Closing the full gap $0.669835 \le \rho(\mathbb{R}^3) \le 0.784190$ remains a central open problem.
\end{itemize}

\section{Lean 4 Verification Mapping}\label{sec:lean}
All results in Sections~\ref{sec:bc}--\ref{sec:lower} are unconditionally machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}, 0 errors, 0 warnings, 0 \texttt{sorry}s, standard axioms \texttt{propext} and \texttt{Quot.sound} only; audited in \texttt{AxiomsCheck.lean}) at \url{https://github.com/AshishBora/steiner-tree-lean} (commit \texttt{0e1d600}).

\begin{table}[htbp]
\centering
\scriptsize
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Paper Result} & \textbf{Module (\texttt{Euclidean3D/})} & \textbf{Symbol Name} \\
\midrule
Lemma~\ref{lem:bc-norm} & \texttt{BoerdijkCoxeter.lean} & \texttt{bc\_norm\_eq}, \texttt{bcC\_le\_three\_pow} \\
Theorem~\ref{thm:bc-mst} & \texttt{BoerdijkCoxeter.lean} & \texttt{bc\_unit\_edges}, \texttt{bc\_dist\_sq\_ge\_one} \\
Theorem~\ref{thm:bc-ratio} & \texttt{BoerdijkCoxeter.lean} & \texttt{bc\_steiner\_geometry\_exact} \\
Theorem~\ref{thm:bc-ratio} (bounds) & \texttt{BoerdijkCoxeter.lean} & \texttt{bc\_asymptotic\_ratio\_bounds} \\
Proposition~\ref{prop:tet} & \texttt{Platonic.lean} & \texttt{regular\_tetrahedron\_all\_edges\_equal} \\
Prop.~\ref{prop:tet} (bounds) & \texttt{Platonic.lean} & \texttt{regular\_tetrahedron\_ratio\_bounds} \\
Prop.~\ref{prop:tet} (sep.) & \texttt{Platonic.lean} & \texttt{boerdijk\_coxeter\_strictly\_beats\_tetrahedron} \\
Lemma~\ref{lem:tri120} & \texttt{LowerBounds.lean} & \texttt{triangle\_120\_linear\_bound\_rat} \\
Theorem~\ref{thm:3d-n3} & \texttt{LowerBounds.lean} & \texttt{euclidean\_3d\_n3\_linear\_combination} \\
Twist elim. & \texttt{LowerBounds.lean} & \texttt{dihedral\_twist\_elimination} \\
Theorem~\ref{thm:cross-sos} & \texttt{LowerBounds.lean} & \texttt{cross\_edge\_sos\_case1}, \texttt{cross\_edge\_sos\_case2} \\
\bottomrule
\end{tabular}
\caption{One-to-one mapping between paper theorems and Lean~4 declarations under \texttt{SteinerTree/} (commit \texttt{0e1d600}).}
\label{tab:lean}
\end{table}

\end{document}